\documentclass[11pt,letterpaper,twoside]{article}
\usepackage[letterpaper,hmargin=1.08in,top=1.05in,bottom=1.03in,headheight=15pt,headsep=19pt,footskip=26pt]{geometry}
\usepackage{amsmath,booktabs,microtype,fancyhdr,tikz,hyperref}
\definecolor{ink}{HTML}{172635}
\definecolor{sea}{HTML}{006660}
\definecolor{light}{HTML}{E4EFED}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={How Much Can Separating Forecast Laws Cost?},pdfauthor={Justin Candler},
pdfsubject={The cost of separating current loss from future exposure in robust policy evaluation}}
\newcommand{\Js}{J_{\mathrm{sched}}}
\newcommand{\Ssched}{S_{\mathrm{sched}}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\done}{\unskip\nobreak\hfill\hbox{\rule{5pt}{5pt}}\par}
\newcommand{\topic}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\newcommand{\proof}{\par\smallskip\noindent\textit{Proof.}\enspace}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}[theorem]

\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-3.3ex plus -.6ex minus -.2ex}{1.6ex plus .2ex}{\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2.35ex plus -.4ex minus -.15ex}{.92ex plus .2ex}{\normalfont\normalsize\bfseries}}
\makeatother
\begin{document}
\thispagestyle{empty}
\vspace*{.34in}
\begin{center}
{\fontsize{24}{28}\selectfont\bfseries How Much Can Separating\\[3pt] Forecast Laws Cost?\par}
\vspace{12pt}
{\large Regret bounds for finite-horizon policy evaluation\par}
\vspace{28pt}
{\large Justin Candler\par}
\vspace{3pt}
{\normalsize Nous Enterprises LLC\par}
\end{center}
\vspace{19pt}
\begin{list}{}{\leftmargin=.29in\rightmargin=.29in}
\item[]\begin{center}\textbf{Abstract}\end{center}
\noindent A demand forecast determines both the expected cost of an order and the stock left for tomorrow. How much can separating these effects inflate an upper bound on policy regret? We compare finite-horizon bounds for the same fixed policy. Both permit a choice at each state and date. The shared calculation uses one law for both effects. The split calculation can use two.

\vspace{6pt}\noindent The ratio of the split to the shared bound can equal the horizon $T$ even with positive decision margins. Suppose losses are bounded, shared exposure stays above a positive floor, and the total variation diameter of all successor rows on each date is at most $0<\delta<1$. With unrestricted state count the worst ratio is $\log_{1/\delta} T+O(1)$. For fixed $n\ge2$ states and time-varying menus it is $(\ln T-\ln\ln T)/\ln(1/\delta)+O(1)$. For stationary menus the supremum instead converges to $1+(n-1)/(1-\delta)$. We prove the last result by bounding the cost of collecting losses on repeated visits to a state.

\vspace{6pt}\noindent In a four-day inventory model with historical prices and synthetic demand, sharing reduced 55 of 72 bounds but changed at most five certification verdicts at any common regret budget. Approximating local disadvantage accounted for 80.92\% of the total excess over exact worst regret. Conditioning this approximation on the current law detects every zero-regret case under freely combinable daily laws. Four further price panels retain the dominance of local approximation, with mixed effects on certification at a fixed tolerance.

\vspace{15pt}\noindent\textit{Keywords.} Robust dynamic programming, policy evaluation, decision margins, inventory control, regret bounds, total variation.
\end{list}
\clearpage
\section{Introduction}\label{sec:intro}

A purchasing rule can give different instructions for an empty store and a store with one unit on hand. If a new forecast changes only the instruction for the empty store, the value of that change depends on whether the store ever opens empty. There is a second difficulty. The demand distribution that makes an order look expensive also determines how much stock remains. A bound that varies these two effects independently may count a mistake today while preserving the very stock that the mistake would have consumed.

Consider one unit of stock and two dates. With probability $q$, high demand causes a unit loss today and empties the store. Otherwise there is no current loss and the unit remains. Tomorrow the loss equals the remaining stock. Every feasible $q\in[0,1]$ therefore gives the same expected total,
\[
                 q+(1-q)=1.
\]
An analyst who takes the largest expected loss today and the largest expected loss tomorrow obtains two. Each number is attainable. Their sum requires demand to be high and low on the same date. Figure~\ref{fig:pair} shows exactly which assumption changes.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}[xshift=0.25cm]
\fill[light] (0,0) rectangle (3.42,2.8);
\draw[ink!55,thin] (0,2.8)--(3.42,2.8)--(3.42,0);
\draw[->] (0,0)--(3.87,0) node[right] {$q$};
\draw[->] (0,0)--(0,3.16);
\node[rotate=90] at (-.77,1.4){Expected loss tomorrow};
\node at (1.68,-.66){Expected loss today};
\draw[sea,very thick] (0,2.8)--(3.42,0);
\foreach \x/\y in {0/2.8,3.42/0} {\fill[sea] (\x,\y) circle(2pt);}
\node[below left] at (0,0){0};
\node[left] at (0,2.8){1};\node[below] at (3.42,0){1};
\fill[ink] (3.34,2.72) rectangle (3.50,2.88);
\draw[thin,ink] (3.52,2.8)--(4.58,2.8);
\node[anchor=west] at (4.68,2.8){\textbf{Separate maximization}};
\node[anchor=west] at (4.68,2.28){The square permits the point $(1,1)$.};
\draw[thin,sea] (1.8,1.33)--(4.58,1.33);
\fill[sea] (1.8,1.33) circle(1.7pt);
\node[anchor=west,sea] at (4.68,1.33){\textbf{One shared demand law}};
\node[anchor=west] at (4.68,.81){The line contains all feasible pairs.};
\node[anchor=west] at (4.68,.35){Each pair sums to one.};
\end{scope}
\end{tikzpicture}
\caption{The local relaxation. The two projections of the feasible line are both $[0,1]$. Taking their Cartesian product adds the shaded combinations off the line.}\label{fig:pair}
\end{figure}

In a longer horizon this error changes the distribution of future decisions. The immediate discrepancy may be small, yet the same separation can recur. Conversely, a high ratio may have little practical importance if its denominator is tiny. We compare the split value $S_T$ with the shared value $J_T$ in both relative and absolute terms. Both calculations evaluate the same policy. In general, each is an upper bound on its regret.

\subsection{What controls the size of the error?}

Three questions organize the analysis. First, can a clear preference for one action protect the evaluation? A positive margin limits which changes of law can reverse a decision. Even a uniform positive margin permits the ratio $S_T/J_T$ to equal $T$. In the example that attains this ratio, the shared value shrinks exponentially.

Second, what happens if the analyst insists on a material level of exposure? We hold the local loss cap and a positive floor on $J_T$ fixed as the horizon grows. If all successor distributions available on a given date are within total variation distance $\delta<1$ of one another, a choice made today loses influence over the distribution of distant states. We exploit that fact by assigning dates to several feasible sequences of laws. Each sequence can reproduce one group of the split losses up to an error that decays geometrically with the spacing of its dates. Balancing the number of sequences against this error gives the logarithmic bound.

Third, how much structure does a near-worst example require? A chain of states can record successive favorable transitions before a reset. A two-state model can instead restart the same experiment on a calendar. Those two ways of keeping track of progress agree in the leading term and differ at the next order. Appendix~\ref{app:fixed} shows why a fixed state budget cannot recover that difference. A further question is what the calendar must change. Theorem~\ref{thm:stat} gives the sharp limiting constant when the menus are stationary. It also shows that changing only the transitions cannot sustain logarithmic growth if the largest loss available at each state stays fixed.

We also give a condition that removes the need for a floor entirely. It requires the loss-maximizing transition at one state to preserve a fraction of the continuation-maximizing transition at every state. The quantifier across states is decisive. Restricting the comparison to the same state permits linear growth.

\subsection{What the comparison measures}

A planner deciding how much to allow for model error needs to know which part of the allowance is an artifact of the calculation. Replacing $S_T$ by $J_T$ removes one such artifact. The shared calculation may still change the demand law as stock changes or overstate future decision error. We separate these effects by changing one restriction at a time. In the inventory example most of the excess comes from the local estimate. This suggests conditioning the estimate on the demand distribution under evaluation. We prove that this refinement identifies exactly when the fixed rule has zero worst regret. We then measure how often each refinement changes whether the rule meets an explicit tolerance for regret.

\section{Relation to prior work}\label{sec:lit}

\subsection{Where the uncertainty is shared}

Robust dynamic programming derives much of its tractability from restrictions on how uncertain choices can be combined. Iyengar~\cite{iyengar} develops the role of rectangularity in robust dynamic programming. Nilim and El Ghaoui~\cite{nilim} give a robust recursion for uncertain transition matrices. Here nature may choose separately at every state and date in \emph{both} evaluations. We change the feasible pairs available at one such decision point.

To describe this distinction precisely, write $U$ for the set of pairs consisting of an expected current loss and a successor distribution. The shared update optimizes over $U$. The split update optimizes over
\[
                       \operatorname{proj}_1 U\times\operatorname{proj}_2 U.
\]
This distinction is already present in the modeling literature. Derman, Geist and Mannor~\cite[Theorem 4.1]{derman} analyze a product of transition and reward sets. Grand-Cl\'ement~\cite[Section 4.2 and Lemma 4.1]{gc} allows joint restrictions on rewards and transitions and explains how to express the one-step reward in expectation. Our problem starts once a joint set has been specified. If that set is already a product, the ratio is one whenever defined. The issue is the price of imposing the product when it adds pairs.

In the state-rectangular model of Wiesemann, Kuhn and Rustem~\cite{wkr}, rows for different actions at one state may be linked, while the sets for different states vary independently. Goyal and Grand-Cl\'ement~\cite{ggc} express each row as a mixture of uncertain probability vectors with fixed weights. Two states can depend on the same factor even when the factors vary independently. Stationarity in the second part of Theorem~\ref{thm:stat} fixes the menu and allows a fresh choice at each visit. The parameter $K$ in the first part counts distinct vectors of maximum losses, regardless of how many factors describe the rows.

Other models limit which deviations can occur together. Mannor, Mebel and Xu~\cite{mannor} study coupling through a bound on deviations from nominal parameters. Li, Kuhn and Sutter~\cite[Theorem 3.12]{li} relate an optimization guarantee to nonrectangularity of transition uncertainty. Even a model with a single policy and freely selectable rows at different states has the gap in Figure~\ref{fig:pair}. Removing dependencies across states cannot explain that example.

The distinction has a concrete inventory interpretation. Xin and Goldberg~\cite{xin} compare advance specification of demand distributions with dynamic choices under moment constraints. Their examples separate agreement about policies from agreement about values. In Theorem~7 of the preprint (v3, p.~25), the static problem is strongly time consistent even though the two values are $5$ and $\sqrt{26}$. In our comparison the ordering rule is fixed from the outset. We can let the law depend on observed stock and still require the same law to govern today's shortage and tomorrow's stock. Section~\ref{sec:inventory} keeps this latter restriction separate from the decision to allow state-dependent laws.

\subsection{How to compare two bounds}

The sum of separate worst cases can exceed the worst case of a sum. Gorissen and den Hertog~\cite{gorissen} study the conservatism that arises from handling terms with shared uncertain parameters separately. Bertsimas et al.~\cite{bertsimas} obtain quantitative comparisons for coupled and constraint-wise uncertainty. Their Theorem~3.2 (preprint v2, p.~18) uses shrinkage factors to bound the ratio of adaptive objective values for convex uncertainty sets in the nonnegative orthant, under positivity and finiteness assumptions. Thus both the direction of the effect and the idea of measuring its size have precedents. In the present recursion a transition row changes the weights attached to later losses. The probabilities of paths contain products of successive choices. Our bounds exploit this additional structure through a common diameter and the spacing of dates.

Iancu, Petrik and Subramanian~\cite{iancu} ask how closely static and time-consistent risk evaluations can approximate one another in multiplicative terms. Their choice of a ratio is especially useful here because changing currency units leaves it unchanged. Both of our evaluations already compose over time. Maximizing each date's unconditional expected loss independently would enlarge the comparison again. Section~\ref{sec:date} gives a strict example.

Another possible approach is to treat the two evaluations as nearby models. Lobel and Parr~\cite{lobel} give sharp value-error bounds in terms of discrepancies in rewards and transitions. In Figure~\ref{fig:pair}, however, the sets of possible losses and the sets of possible transitions agree exactly in projection. The absent information is which values can occur together. The proof below uses the classical total variation contraction of a Markov kernel~\cite{gaubert} to control the propagation of this local mismatch.

\subsection{From prediction error to policy regret}

State visitation also enters the analysis of exploration. Xie et al.~\cite[Lemma 14, p.~19]{xie} characterize coverability by taking the supremum over policies separately for each state--action occupancy, summing at a fixed stage, then maximizing over stages. The same identity is Lemma~3 on page~7 of preprint v1. In Theorem~\ref{thm:stat} we maximize visits to one state over a set of dates. At each visit we may have to abandon the transition that makes the next visit most likely. Bounding the loss from that change is what turns a visitation estimate into a regret comparison.

The performance difference identity of Kakade and Langford~\cite{kakade} weights local action disadvantages by the states a policy visits. Farahmand~\cite{farahmand} and Hu, Kallus and Uehara~\cite[Condition 1 in the full paper]{hu} explain how the distribution of small action gaps affects policy loss. We use a margin computed under the forecast and a separate allowance for error in continuation costs. The predicted margin is observable within the model even when the true action gap is unknown.

This question also differs from learning a prediction rule against a downstream decision loss, as in Elmachtoub and Grigas~\cite{spo}, or choosing a minimax-regret policy, as in Rigter, Lacerda and Hawes~\cite{rigter}. Their Bellman formulation addresses regret relative to a model-specific optimal policy. A conservative local loss in our recursion can exceed that policy disadvantage even when the shared update is used. We hold the rule fixed and ask how much additional conservatism splitting introduces. The matching bounds below quantify the roles of the horizon and the number of states under a positive exposure floor.

\section{Policy evaluation under a shared law}\label{sec:model}

\subsection{Two recursions}
A law is a probability distribution for the shock faced at one decision point. The policy specifies what the controller will do. The choice of law specifies how we evaluate that decision. For example, if the shock is demand, a law assigns probabilities to different quantities requested. The ordering rule and opening stock then determine the distribution of closing stock.
 
Consider a finite state space \(E\) and dates \(d=0,\ldots,T-1\). Fix a deterministic policy. At each date and state \(i\), nature can choose a law \(q\) from a nonempty compact menu. The local loss \(\ell_i(q)\ge0\) and the next-state probability row \(p_i(q)\) are continuous in \(q\). Menus and both functions may vary by date. We suppress their date indices. A selection at one state and date imposes no restriction at another. Equivalently, each menu is a compact set of feasible pairs \((\ell,p)\). Write \(pv=\sum_zp(z)v(z)\), and \([x]_+=\max(0,x)\).

\topic{Shared and split values.} Start both recursions at \(J_0=S_0=0\). With \(t+1\) decisions remaining, define
\begin{align*}
 J_{t+1}(i)&=\max_q\{\ell_i(q)+p_i(q)J_t\},\\
 S_{t+1}(i)&=\max_q\ell_i(q)+\max_q p_i(q)S_t.
\end{align*}
The subscript counts remaining decisions. At a given step the date is $T-t-1$. In the first line a single $q$ governs both terms. In the second line the two maxima may have different witnesses.

Write \(L_i=\max_q\ell_i(q)\). Choose a law attaining \(L_i\) and denote its row by \(G_i\). Let \(P_i\) be a row attaining the second maximum in \(S_{t+1}(i)\). When there are ties, choose the two selectors consistently with the hypotheses being tested. Then
\begin{equation}\label{eq:one}
 J_{t+1}(i)\ge L_i+G_iJ_t,\qquad J_{t+1}(i)\ge P_iJ_t .
\end{equation}
The second inequality uses nonnegative losses. Induction gives \(0\le J_t\le S_t\). We call $J_T(i)$ the shared exposure at $i$. All vector comparisons are componentwise. Ratios refer to a common starting state with \(J_T(i)>0\).

\begin{center}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}l p{.73\linewidth}@{}}
\toprule
\textbf{Notation} & \textbf{Meaning in the comparison}\\
\midrule
$d,\ t,\ T$ & Calendar date, remaining decisions and horizon.\\
$\ell_{d,i}(q),\ L_{d,i}$ & Loss at state $i$ under law $q$ and its maximum over laws.\\
$L,\ j_0,\ \delta$ & Loss cap, shared exposure floor and same-date row diameter bound.\\
$G_i,\ P_i$ & Rows chosen for maximum loss and maximum split continuation.\\
$k,\ \kappa,\ K$ & Coverage fraction, profile index and number of distinct daily loss profiles.\\
$J,\ S$ & One law or two at a given state and date.\\
$\Js,\ \Ssched$ & The corresponding evaluations with one law of demand per date governing transitions across all stocks.\\
$W,\ b$ & Worst regret over schedules and budget for certification. A superscript $c$ denotes a law-conditioned allowance.\\
\bottomrule
\end{tabular*}
\end{center}

\topic{Transition overlap.} For probability rows \(u,v\), write
\[
 \TV(u,v)=\tfrac12\sum_z|u(z)-v(z)|=1-\sum_z\min\{u(z),v(z)\}.
\]
A transition diameter bound \(\delta\) applies to \emph{every} pair of feasible successor rows at the same date, even from different states. It need not hold across dates. A bound on forecast error within one state does not imply this restriction.

\topic{Policy regret.} For a fixed true model, let \(V_d^*\) be optimal expected cost and \(Q_d^*(i,a)\) the expected cost from taking \(a\) and continuing optimally. Both policies face the same terminal cost. The conditional regret \(r_d(i)=Q_d^*(i,\pi_d(i))-V_d^*(i)\) is nonnegative. With actual state probabilities \(w_d^\pi(i)\), telescoping gives
\[
 \operatorname{Cost}(\pi)-\operatorname{Cost}^*=\sum_{d=0}^{T-1}\sum_{i\in E}w_d^\pi(i)r_d(i).
\]
Indeed, expanding $Q_d^*$ gives expected current cost plus expected $V_{d+1}^*$. After averaging under the visited states, every intermediate value cancels the corresponding term at the next date. The terminal payment is common to both policies. If the true conditional laws are feasible and their local losses dominate these regrets, iteration of the shared recursion bounds this sum by the expectation over the initial state of \(J_T\). For models linked across dates or states, even \(J_T\) may overestimate worst-case regret.

\subsection{A forecast margin and an allowance for continuation error}\label{sec:local}
Consider two actions. Given a shock, let \(\chi\) be the predicted cost of the alternative minus the predicted cost of the selected action, including continuation. For nominal shock law \(p\), the predicted margin is \(M=p\cdot \chi\ge0\). Let $g$ denote the corresponding contrast using optimal continuation under a feasible model. Suppose that a nonnegative allowance $e$ satisfies $q\cdot(\chi-g)\le e$ for every feasible current law $q$ and continuation model. A pointwise bound $\chi-g\le e$ suffices, but the expectation condition alone will be useful in the inventory exercise. The conditional regret $[-q\cdot g]_+$ is then bounded by
\[
 \ell(q)=[e-q\cdot \chi]_+
 \le [e+\TV(p,q)(\max \chi-\min \chi)-M]_+.
\]
The second inequality follows by moving at most \(\TV(p,q)\) probability mass across the range of \(\chi\). Here TV concerns the shock law. A bound on the diameter of the induced successor rows does not generally bound distances between shock laws. Two shocks can lead to the same inventory and incur different shortage costs.

For example, a combined allowance $e+\TV(p,q)(\max \chi-\min \chi)=1.2$ against a margin of \(0.8\) at a state visited with probability \(0.03\) contributes at most \(0.012\) on that date. A nominal visit probability of zero would miss this contribution. The loss calculation and the state distribution must be considered together.

\topic{Evaluating the shared update.} On a common finite shock space, fix the successor map or the conditional successor kernel given a shock, independently of $q$. For a continuation $v$, let $u$ list the conditional expected successor values by shock, so that $p_i(q)v=q\cdot u$. Define \(\varphi(v)=\max_q q\cdot v\) over the local menu. Then
\begin{align*}
 \max_q\{[e-q\cdot \chi]_++q\cdot u\}
 &=\max\{\varphi(u),e+\varphi(u-\chi)\},\\
 \max_q[e-q\cdot \chi]_++\max_q q\cdot u
 &=[e+\varphi(-\chi)]_++\varphi(u).
\end{align*}
The first identity follows by writing the objective as $\max\{q\cdot u,e+q\cdot(u-\chi)\}$. It interchanges the maximum over laws and the maximum over the two affine branches. Each update needs just two evaluations of the support function. Thus the split expression need not save any such evaluations in this setting, even if its two terms are easier to interpret separately. At a common continuation, the updates agree exactly when the loss and continuation have a common maximizer. Indeed at a joint optimizer the two shortfalls from the separate maxima are nonnegative and sum to the difference.

\subsection{A bound in cost units}\label{sec:add}

When the shared exposure is small, the amount by which separation inflates the allowance can be more informative than a ratio. There is a local test for this amount. Write $\Phi_i(v)=\max_q\{\ell_i(q)+p_i(q)v\}$ and $\Psi_i(v)=L_i+\max_q p_i(q)v$. At a common continuation $v$, put $\Delta_i(v)=\Psi_i(v)-\Phi_i(v)$ and let $\alpha_i$ be the total variation diameter of the successor rows at $i$ on that date.

\begin{proposition}[Local and accumulated excess]\label{prop:excess}
For a continuation vector $v$, define its span by $\operatorname{sp}(v)=\max_z v(z)-\min_z v(z)$. At each state,
\[
 0\le \Delta_i(v)\le \min\{L_i,\alpha_i\operatorname{sp}(v)\}.
\]
For $D_t=S_t-J_t$, let $p_i^J$ and $p_i^S$ attain the separate continuation maxima at $J_t$ and $S_t$, respectively. The total excess satisfies
\[
 \Delta_i(J_t)+p_i^J D_t\ \le\ D_{t+1}(i)\ \le\ \Delta_i(J_t)+p_i^S D_t .
\]
\end{proposition}

\proof For the first upper bound, use the continuation maximizer in the shared update and discard its nonnegative current loss. For the second, use the loss maximizer and bound the difference between the two continuation expectations by total variation times the span. For the last assertion write
\[
 D_{t+1}(i)=\Delta_i(J_t)+\max_q p_i(q)S_t-\max_q p_i(q)J_t .
\]
Using $p_i^J$ for both continuation terms gives the lower estimate. Using $p_i^S$ gives the upper estimate.\done

A large forecast error at a node is therefore insufficient by itself to produce a large excess. If every successor has the same continuation value, changing the row costs nothing at that step. If the current loss can never be positive there, nothing is gained by assigning it a second distribution. Iterating the upper inequality weights the local excess by the states reached under the split continuation choices. This is usually more informative than adding the largest discrepancy from each date.

\subsection{A still looser comparison}\label{sec:date}

Let \(x_d(\omega)\) be the expected loss on date \(d\) starting at \(i\) under a table \(\omega\) selecting a single feasible law at each state and date. Then
\[
 J_T(i)=\max_\omega\sum_d x_d(\omega),\qquad
 S_T(i)\le\sum_d\max_\omega x_d(\omega)\le T J_T(i).
\]
The equality is backward induction. For a given date, follow the split transitions up to that date and then maximize loss. This realizes the split contribution on that date. Nonnegativity gives the last inequality. The first inequality can be strict. With no loss at date zero, choose at date zero between deterministic branches paying a unit only at date one or only at date two. All later choices are fixed. Then \(J_3=S_3=1\), while the sum of datewise maxima is two.

\section{How separation accumulates over time}\label{sec:main}
\subsection{The limit of coverage within a state}
One way to restrict the example in Figure~\ref{fig:pair} is to require the loss maximizer to keep some probability on every successor favored by the continuation maximizer. We first compare the two rows at the same state. The parameter $k$ is a lower bound on the retained fraction, even for successors of very small probability.
\begin{theorem}[Same-state coverage]\label{thm:1}
 Suppose $G_i(z)\ge kP_i(z)$ for all $i,z$ at every date, with $0\le k\le1$. Then for $T\ge1$,
\[
 S_T\le [1+(T-1)(1-k)]J_T .
\]
\end{theorem}
\proof Put $f_t=1+(t-1)(1-k)$. We have $S_1=J_1$. If $S_t\le f_tJ_t$ with $f_t\ge1$, (1) yields
\[
 S_{t+1}(i)\le J_{t+1}(i)+(f_t-k)P_iJ_t
 \le (1+f_t-k)J_{t+1}(i).
\]
The induction gives the upper bound. For $k=1$ the two selected probability rows coincide and equality follows. For $k<1$ the following two-state construction attains the coefficient even with positive overlap and a positive margin.

\topic{Construction.} Fix $0<\rho<1$ and $0\le k<1$. The inactive state is absorbing with costs zero and one. Start live. At both states evaluate the nominally cheaper action. In the live state both actions have the same transition. A live successor has probability $x\in[k\rho,\rho]$. At a date with threshold $\beta$, the selected action pays $\beta$ on an inactive successor and zero otherwise. The alternative pays $1-\beta$ on a live successor and zero otherwise. Thus the expected contrast is $x-\beta$ and the actual conditional regret is $[\beta-x]_+$. Continuation cancels. Put
\[
 p=(\rho+k\rho)/2,\quad C=(1-k)\rho/4,\qquad
 \beta_1=k\rho+C,\quad \beta_t=k\rho+(1-k)C \rho^{t-1}\quad(t\ge2).
\]
Here $t$ counts remaining decisions and $p$ is the nominal live probability. All costs lie in $[0,1]$ and $p-\beta_t\ge C$. The live ambiguity interval is the TV ball centered at $p$ with radius $(1-k)\rho/2$. The loss row at $k\rho$ dominates $k$ times the continuation row at $\rho$ on both successors. All pairs of rows have overlap at least $1-\rho$.

\topic{Evaluation.} The joint objective is convex in $x$, hence maximized at an endpoint. At one date both values equal $C$. At $t\ge2$ both joint endpoints give $C \rho^{t-1}$ by induction. The separated update takes the loss at $k\rho$ and survival at $\rho$. Thus at the live state
\[
 J_t=C \rho^{t-1},\qquad S_t=[1+(t-1)(1-k)]C \rho^{t-1}.
\]
In particular $k=0$ gives ratio $T$ with fixed margin $\rho/4$ and overlap $1-\rho$. Even symmetric same-state coverage permits equality if $\rho\le1/(1+k)$, since then $1-\rho\ge k(1-k\rho)$.\done

\topic{Scale matters.} At $k=0$ the ratio is maximal while the absolute difference $(T-1)C\rho^{T-1}$ tends to zero. Thus even a tight ratio bound can be uninformative about the cost of a particular decision. The next two sections give a way to control the ratio when the denominator stays above a fixed positive level.

\subsection{Interleaving adverse laws across dates}\label{sec:interleave}

Suppose we want a feasible plan to reproduce every third loss in the split calculation. We can take the immediate loss on the first such date, then follow the split continuation choices for two dates. The next loss will generally have the wrong state distribution. The point of waiting is that the intervening transitions reduce the error. Three plans, each starting with a different date, account for the entire horizon. Table~\ref{tab:stripe} illustrates the construction.
\begin{theorem}[Interleaved evaluation]\label{thm:2}
 Suppose $0\le\ell\le L$ and every pair of feasible transition rows at a common date has total variation distance at most $\delta$, where $0<\delta<1$. For every positive integer $h$ and starting state,
\[
 S_T\le hJ_T+(T-h)_+ L\delta^h. \tag{2}\label{eq:stripe}
\]

\end{theorem}
\proof Index calendar dates by $0,\ldots,T-1$. The separated value is the expected sum of the local maxima under the transition plan $P$. Partition the dates by their residues modulo $h$. For each residue construct a feasible shared plan. At dates in that class it uses a law attaining the local maximum, with transition row $G_i$. At all other dates it uses the law giving $P_i$. Nonnegativity allows us to discard the losses on all other dates for a lower estimate of that plan's value.

At the first selected date the plan has exactly the separated state distribution. Immediately after a selected date the two distributions are mixtures of feasible rows at that date, possibly with different mixing weights. In fact, for \emph{any} two probability distributions $\mu,\nu$ on the states at that date, convexity gives
\[
 \TV(\mu G,\nu P)
 =\TV\left(\sum_{i,j}\mu_i\nu_jG_i,\sum_{i,j}\mu_i\nu_jP_j\right)
 \le\sum_{i,j}\mu_i\nu_j\TV(G_i,P_j)\le\delta .
\]
Thus an earlier discrepancy in the state probabilities does not add a second error at this step.

Over the next $h-1$ transitions both plans use $P$. Each transition contracts total variation by a factor at most $\delta$ \cite{gaubert}. Indeed, remove the common mass of the two input distributions. The residual masses each equal their TV distance. If positive, normalizing them gives two mixtures of rows at distance at most $\delta$. Thus the distributions at the next selected date differ by at most $\delta^h$. An expected local maximum in $[0,L]$ changes by at most $L\delta^h$.

Sum over the $h$ plans. Exactly $(T-h)_+$ dates follow an earlier selection in their class. In particular,
\[
 S_T(i)\le \sum_{r=0}^{h-1}\text{expected loss of plan }r
                 +(T-h)_+L\delta^h.
\]
Each plan uses a single law per node, proving (2) even if $h>T$.\done

\begin{table}[!ht]
\centering\small
\caption{Three feasible plans for eight dates. Each column assigns the loss selector $G$ to one plan and the continuation selector $P$ to the others.}\label{tab:stripe}
\medskip
\newcommand{\selectG}{\textbf{\color{sea}G}}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Calendar date & 0&1&2&3&4&5&6&7\\
\midrule
Plan 0 &\selectG&P&P&\selectG&P&P&\selectG&P\\
Plan 1 &P&\selectG&P&P&\selectG&P&P&\selectG\\
Plan 2 &P&P&\selectG&P&P&\selectG&P&P\\
\bottomrule
\end{tabular}
\end{table}

For example, the first plan agrees with the split state distribution at date zero. Its choice of $G$ there can change the distribution at date one by at most $\delta$. The two subsequent choices of $P$ reduce this to $\delta^3$ by date three. Across the three plans, the first three charges are exact and the five remaining charges each incur an error of at most $L\delta^3$.

\topic{Sharp short horizons.} In Theorem 1 set $k=0$, $\rho=\delta$ and replace $C$ by $L$ for abstract losses, using just the two endpoint pairs with losses $L\delta^{t-1}$ and zero. Then $J_T=L\delta^{T-1}$ and $S_T=TJ_T$. This attains (2) at $T=h+1$ and attains the factor $T$ whenever the required floor is at most $L\delta^{T-1}$.

\section{How many states sustain a large ratio?}\label{sec:states}
\subsection{A stationary construction}
To make the ratio large without making the shared value small, consider a chain that pays for progress with the risk of a reset. The model below has the same menus on every date. Its depth $m$ is allowed to depend on the horizon.

\topic{Construction.} Fix $0<\delta<1$ and $L>0$.
Consider states $z=0,\ldots,m$ with $m\ge1$, starting at $m$. The index $z$ measures distance from state zero. A reset sends the process to $m$ with certainty. An advance sends it to $(z-1)_+$ with probability $\delta$ and otherwise resets. Every row places at least $1-\delta$ on $m$. Put
\[
 H_0=\frac{L}{1-\delta^{m+1}},\quad H_z=H_0\delta^z,\quad
 \lambda=(1-\delta)H_m,\qquad w_z=H_z-\delta H_m .
\]
Reset earns loss $w_z$ and advance earns zero. We have $w_m=\lambda$, $w_0=L$, and $0<w_z\le L$ for $L>0$. As a state approaches zero, its available loss grows. Collecting that loss forces the shared plan back to the start. The heights $H_z$ have been chosen so that each step toward zero multiplies height by $1/\delta$. This exactly offsets the probability $\delta$ of making progress. The shared plan must decide when to collect. The split calculation collects at every date and still attempts to advance.

\topic{Exact evaluation.} For $T\ge1$,
\[
 J_T(m)=T\lambda,\qquad
 \frac{S_T(m)}{J_T(m)}
 =\frac1T\sum_{u=0}^{T-1}(1+\min(u,m))
 =m+1-\frac{m(m+1)}{2T}\quad(T\ge m),
 \tag{3}\label{eq:st}
\]
where the restriction applies only to the last equality.

For the shared value, $J_1(z)=w_z$. If $J_t(z)=(t-1)\lambda+w_z$, advancing gains at most $w_z$ in continuation over a reset because $\delta(H_{(z-1)_+}-H_m)\le w_z$. Thus resetting attains the joint maximum and gives the induction step.

For the separated value, $S_t(z)$ is nonincreasing in $z$ by induction, so advance always maximizes continuation. The separated plan therefore charges $w_z$ at each date while advancing. After $u$ transitions starting at $m$, put $v=\min(u,m)$. The number of consecutive advances since the last reset, capped at $v$, has probabilities $(1-\delta)\delta^j$ for $0\le j<v$ and $\delta^v$ for $j=v$. Each such run puts the process at $m-j$. The expected height is
\[
 \sum_{j=0}^{v-1}(1-\delta)\delta^j H_{m-j}+\delta^v H_{m-v}
 = H_m[1+(1-\delta)v].
\]
Subtracting $\delta H_m$ gives $(1+v)\lambda$. Summation proves (3).\done

\topic{What the example achieves.} Increasing depth by one adds nearly one to the ratio when $m$ is small relative to $\sqrt T$. The shared value is proportional to $T\delta^m/(1-\delta^{m+1})$. Depth therefore cannot grow arbitrarily quickly if a fixed amount of shared loss must remain attainable.

\subsection{The unrestricted worst case}

The construction explains the logarithmic scale. A depth of $m$ rewards the split calculation roughly $m$ times as much as the shared calculation. Maintaining the floor requires enough dates to compensate for a factor of order $\delta^m$. The next result makes the balance quantitative.
\begin{theorem}[Unrestricted state count]\label{thm:3}
 Fix $0<\delta<1$, $L>0$ and $j_0>0$. Let $D_T$ be the supremum of $S_T(i)/J_T(i)$ over all models and starting states satisfying the hypotheses of Theorem 2 with $J_T(i)\ge j_0$. The finite state space and menus may depend on $T$. Set
\[
 x=\log_{1/\delta}\!\left((1-\delta)LT/j_0\right),\qquad m=\lfloor x\rfloor .
\]
Whenever $1\le m\le T$, the class is nonempty and
\[
 m+1-\frac{m(m+1)}{2T}\ \le D_T\le x+\frac1{1-\delta}.
 \tag{4}\label{eq:unrestricted}
\]
In particular $D_T=\log_{1/\delta}T+O(1)$ at fixed parameters.

\end{theorem}
\proof Choose $h=\lceil x\rceil$ in (2). Writing $s=h-x$, the excess above $x$ is at most $s+\delta^s/(1-\delta)$. This convex function equals $1/(1-\delta)$ at both endpoints of $[0,1]$. For the lower bound the cascade has $T\lambda\ge T(1-\delta)L\delta^m\ge j_0$. Apply (3). The correction $m(m+1)/(2T)$ tends to zero. The construction uses $m+1$ states and is stationary within each horizon. These bounds do not determine the optimal additive term.\done

\subsection{What a two-state model can achieve}

A state can record progress, but a calendar can do part of the same work. Suppose a model restarts after a prescribed number of dates. Each restart lets nature incur a fresh loss and thereby helps to meet the exposure floor. It also takes time. There are only about $T/m$ opportunities to run a block of length $m$. This is the source of the $\ln\ln T$ correction.

 Set $L=1$ and impose a predicted margin floor $0<\mu\le\delta/4$. Now write $x=\log_{1/\delta}T$. Use a block of $m$ live-or-inactive dates from Theorem 1 with $\rho=\delta$, $k=0$ and $C=\delta/4$. Restart the index of $\beta_t$ within each block, counting only its remaining active dates. Follow each block by one reset date. In either state both actions then go to the live state with certainty and have constant costs zero and one respectively. This date has margin one, zero regret and identical rows. It makes the continuation at the end of each block independent of the state.

Adding a constant to both successor values adds that constant to either Bellman maximum. Thus $N$ blocks, starting live, give exactly
\[
 T_{\rm used}=N(m+1),\qquad J=NC\delta^{m-1},\qquad S=mJ.
\]
Choose a fixed $c>0$ with $j_0\delta^{c+1}/C<1/2$. For large $T$ take $m=\lfloor x-\log_{1/\delta}x-c\rfloor$ and $N=\lceil j_0/(C\delta^{m-1})\rceil$. Since $\delta^{m-1}\ge x/(\delta^{c+1} T)$, we have $N\le1+j_0\delta^{c+1} T/(Cx)$. Since $(m+1)/x\to1$, we have $\limsup T_{\rm used}/T\le j_0\delta^{c+1}/C<1/2$. Append neutral reset dates to fill the horizon. This gives $j_0\le J<j_0+C\delta^{m-1}$ and $D_T\ge m$. The rounding changes $m$ by less than one, and $\log_{1/\delta}x$ differs from $\log_{1/\delta}\ln T$ by a constant.

For abstract losses, multiply the unit-loss example by $L$ and apply the construction with floor $j_0/L$. Appendix~\ref{app:fixed} proves the matching upper bound. It must hold even if an adversary varies the available choices arbitrarily from one date to the next.

\begin{corollary}[Fixed state budget]\label{cor:fixed}
Let $D_{T,n}$ denote the supremum of Theorem~3 with at most $n$ states. For each fixed $n\ge2$,
\[
 D_{T,n}=\frac{\ln T-\ln\ln T}{\ln(1/\delta)}+O(1).
\]
The constant may depend on $n,\delta,L,j_0$.
\end{corollary}
The lower witness uses time-varying menus. Theorem~\ref{thm:stat} treats stationary menus separately. Corollary~A.2 gives the converse state requirement for the unrestricted rate. A bounded additive gap from $\log_{1/\delta} T$ requires at least order $\ln T$ states. The stationary construction has exactly this order.

\subsection{Can the losses arise from actual decisions?}\label{sec:embed}

So far we have allowed the modeler to specify a menu of losses directly. A decision model is more restrictive. The loss must arise because an alternative action, which appeared more expensive under the forecast, is cheaper under a feasible law. We now realize the stationary construction under this requirement.

Assume the common diameter bound of Theorem~2. Consider two actions whose transition laws agree for each feasible model. Both costs lie in $[0,1]$ and depend on the successor. The nominal law must be feasible at each state. Take the local loss to be conditional regret. Write $g$ for alternative cost minus chosen cost and $\mu>0$ for a lower bound on its nominal mean. As $\max g-\min g\le2$, any feasible law has conditional regret bounded by
\[
 L_*=\min\{1,(2\delta-\mu)_+\}.
\]
Assume $0<\mu\le1$, since a larger margin is infeasible. Over this class a positive loss is possible precisely when $\mu<2\delta$. For example, at $\mu=1$ a nominal law supported on contrast $+1$ can shift probability $3/4$ to contrast $-1$, generating regret $1/2$ at diameter $3/4$. A floor $J_T\ge j_0>0$ is feasible exactly when $j_0\le TL_*$. For sufficiency with $j_0>0$, we necessarily have $L_*>0$. Use two successors with contrasts $+1,-1$. At every node allow the nominal probability $(1+\mu)/2$ of the first successor and the adverse probability $(1-L_*)/2$. Their distance is $(\mu+L_*)/2\le\delta$. Taking the adverse law at every date gives $J_T=TL_*$.

\topic{Realizing the lower bound in (4).} Take $L=L_*>0$. Replace $m$ by two copies $m^{\scriptstyle +},m^{\scriptstyle -}$ with the same menu. Give $m^{\scriptstyle -}$ contrast $-1$ and all other successors contrast $+1$, using costs zero and one. Write $e_z$ for a point mass. Put
\[
 \alpha=\max\{\delta,(1+\mu)/2\},\qquad \xi_z=(1-w_z)/2 .
\]
Use $z=m$ at either copy. Each menu contains the following three laws.
\begin{align*}
 \text{nominal}\quad &\alpha e_{m^{\scriptstyle +}}+(1-\alpha)e_{m^{\scriptstyle -}},\\
 \text{reset}\quad &\xi_z e_{m^{\scriptstyle +}}+(1-\xi_z)e_{m^{\scriptstyle -}},\\
 \text{advance}\quad &(\alpha-\delta)e_{m^{\scriptstyle +}}+(1-\alpha)e_{m^{\scriptstyle -}}+\delta e_{(z-1)_+}.
\end{align*}
Since $w_z\le 2\delta-\mu$ and $w_z\le 1$, we have $\xi_z\ge\max\{0,(1+\mu)/2-\delta\}=\alpha-\delta$. Also $\xi_z\le1/2\le \alpha$. Thus all rows share the first two masses of the advance law. Their total is $1-\delta$. Nominal and advance have mean contrast $2\alpha-1\ge\mu$. Reset gives regret $w_z$. Both actions have the same transitions under a given law, so continuation cancels from their contrast. Both copies have equal values at every horizon by induction. Thus the nominal row only duplicates reset continuation with zero loss, and (3) is unchanged. This requires $m+2$ states and gives the same unrestricted asymptotic in this decision class.

The ceiling uses TV control over the law that determines costs. If additional shocks affect costs and only successor marginals are controlled, the ceiling need not hold.

\section{Two ways to bound the ratio uniformly}\label{sec:coverage}

\subsection{Coverage across states}
The logarithmic example repeatedly collects losses at states that the continuation rule makes reachable. A lower bound on overlap can still allow the loss-maximizing law to avoid a particular successor altogether. A directional lower bound on each coordinate rules out that possibility. The difference from Theorem~1 is the freedom to choose the two source states independently.
\begin{theorem}[Cross-state coverage]\label{thm:4}
 Suppose maximizing rows can be selected simultaneously at each date so that for a common $k\in[0,1]$,
\[
 G_i(z)\ge kP_j(z)\quad\mathrm{for\ every\ }i,j,z .
 \tag{5}\label{eq:coverage}
\]
Then, for $T\ge1$, the exact universal factor is
\[
 S_T\le F_T J_T,\qquad F_T=\sum_{h=0}^{T-1}(1-k)^h .
\]
For $k>0$, $F_T\le1/k$.
\end{theorem}
Condition (5) protects each successor carrying probability under $P_j$, even if its mass is arbitrarily small. It compares the loss and continuation maximizers in one direction. Requiring every feasible row to dominate every other row would be stronger.

\proof For any two entry distributions $g,p$ with $g\ge kp$ coordinatewise, we claim $gJ_t\ge k pS_t$. The claim holds at zero. By the induction hypothesis and (5), $G_iJ_t\ge kP_j S_t$ for every $i,j$. Average first over $j$ with law $p$ and then over $i$ with law $g$. Write $L$ for the vector of current loss maxima and use $gL\ge kpL$. Then
\[
 gJ_{t+1}\ge gL+\sum_{i,j}g(i)p(j)G_iJ_t
 \ge kpL+k\sum_jp(j)P_jS_t=kpS_{t+1}.
\]
Applying the claim at $G_i,P_i$ yields
\[
 S_{t+1}(i)\le J_{t+1}(i)+(1-k)P_i S_t
 \le [1+(1-k)F_t]J_{t+1}(i)
\]
by induction, $P_iS_t\le F_t P_iJ_t$ and (1). This proves the geometric bound.

\topic{Equality.} For $k<1$ put $\eta=1-k$ and $C=\eta/2$. Use the two-action costs from Theorem 1 in a high state with $x\in[k,1]$, nominal probability one and $\beta_t=k+C\eta^{t-1}$. The low state has costs zero and one and returns high with probability $k$. The forecast margin is at least $C$. For $t\ge1$,
\[
 J_t(H)=C,\quad J_t(L)=C(1-\eta^{t-1}),\quad S_t(H)=CF_t .
\]
Indeed the low state averages the preceding values with weights $k,\eta$. For $t\ge2$ the high joint endpoints tie since the extra loss $C\eta^{t-1}$ at $k$ equals the lost continuation $\eta[J_{t-1}(H)-J_{t-1}(L)]$. At $t=1$ the loss alone gives $C$. Assuming the preceding high separated value is at least the low one, splitting adds $C\eta^{t-1}$ to the preceding high value. The low separated value averages the preceding values, so the ordering persists from the initial tie. The loss rows both send mass $k$ high and the continuation rows send $1,k$ respectively, verifying (5). At $k=1$, give both states the same menu at every date. Use costs zero and one in opposite orders on the two successors. Let nominal and adverse probabilities of contrast $+1$ be $3/4$ and $1/4$ respectively, with contrast $-1$ otherwise. The margin and adverse regret both equal $1/2$. Both states have value $t/2$ under either recursion, so all continuation rows tie. Choose the adverse row for both selectors.\done

\subsection{When the same losses recur}\label{sec:stationary}

Fixing the number of states costs a term of order $\ln\ln T$ when menus may vary over time. Keeping the largest available loss at each state fixed across dates has a much stronger effect. If a state repeatedly offers a large loss, a feasible plan can spend its effort reaching that state and collect the loss whenever it arrives. We need to quantify the visits lost by collecting.

\begin{theorem}[Recurring losses and the stationary limit]\label{thm:stat}
Under the assumptions of Theorem~2 let $n$ be the number of states and $K$ the number of distinct vectors $(L_{d,i})_{i\in E}$ of daily maximum losses. Then
\[
                 S_T\le\left(1+\frac{K(n-1)}{1-\delta}\right)J_T .
\]
No exposure floor is required. Let $D^{\rm stat}_{T,n}$ be the supremum in Corollary~\ref{cor:fixed} restricted to stationary menus of pairs. For fixed $n\ge 2$ and fixed $L,j_0>0$, $0<\delta<1$,
\[
              \lim_{T\to\infty}D^{\rm stat}_{T,n}
                   =1+\frac{n-1}{1-\delta}.
\]
For one state the values coincide.
\end{theorem}

\proof Index the $K$ profiles by $\kappa$. For each profile $L^\kappa$ fix a minimizing state $i_\kappa$. On a date $d$ with this profile let $m_d=L^\kappa_{i_\kappa}$. For every state $i$,
\[
 L_{d,i}=m_d+\sum_{z\ne i_\kappa}(L_z^\kappa-m_d)\mathrm{1}_{\{i=z\}}
 \le m_d+\sum_{z\ne i_\kappa}L_z^\kappa\mathrm{1}_{\{i=z\}} .
\]
Here $\mathrm{1}$ denotes an indicator. The first term is charged every day in every state. Collecting at each visit is feasible, so $\sum_d m_d\le J_T$.

Fix a profile $\kappa$ and a state $z\ne i_\kappa$. Put $f_d(i)=1$ if date $d$ has this profile and $i=z$, and zero otherwise. Let $v_d(i)$ be the maximum expected number of such visits from $d$ onward. With calendar subscripts and $v_T=0$,
\[
 v_d(i)=f_d(i)+\max_q p_{d,i}(q)v_{d+1},\qquad
 \operatorname{sp}(v_d)\le 1+\delta\operatorname{sp}(v_{d+1})
                         \le\frac{1}{1-\delta}.
\]
The middle bound compares maximizing rows at different states. Use a visit-maximizing row except where $f_d(i)=1$, and there take the loss-maximizing row. Denote this kernel by $H_d$. Giving up the visit-maximizing row sacrifices at most $\delta/(1-\delta)$ future visits each time we collect. Consequently
\[
 v_d\le f_d/(1-\delta)+H_dv_{d+1},\qquad
 J_{T-d}\ge L^\kappa_z f_d+H_d J_{T-d-1},
\]
where $L^\kappa_z$ is the selected component of profile $\kappa$. Backward induction yields $(1-\delta)L^\kappa_z v_0\le J_T$. The split plan uses feasible transition rows, so it earns at most $L^\kappa_z v_0$ from these visits. Summing over the $K(n-1)$ pairs and adding the minimum components proves the inequality.

\topic{A stationary family approaching the bound.} Write $m=n-1$ and label the states $0,\ldots,m$. At each state one choice collects $l_i$ and returns to zero. The other follows a feasible row $Q_i$ at zero loss. We only need a lower bound from this choice. With $0<\varepsilon<\delta$, $s=\delta-\varepsilon$ and $e_i$ a point mass, put
\begin{align*}
 Q_0&=(1-\varepsilon)e_0+\varepsilon e_1,\\
 Q_i&=(1-\delta)e_0+s e_i+\varepsilon e_{i+1} &&(1\le i<m),\\
 Q_m&=(1-\delta)e_0+\delta e_m.
\end{align*}
Every row places at least $1-\delta$ at zero. Define the losses backwards by
\[
 l_m=L,\qquad l_i=\varepsilon l_{i+1}/(1-s)\quad(1\le i<m),
 \qquad l_0=\varepsilon l_1.
\]
The farther states pay more but are harder to reach. The calibration gives $Q_i l\le l_i+l_0$ for every $i$. In fact $Q_0l=(2-\varepsilon)l_0$, $Q_il=l_i+(1-\delta)l_0$ for $0<i<m$, and $Q_ml=\delta l_m+(1-\delta)l_0$. Collecting is therefore jointly optimal by induction, with $J_T(i)=l_i+(T-1)l_0$ for $T\ge1$.

Starting at zero, the split plan can collect every day while following $Q$, giving at least $\sum_{u=0}^{T-1}(Q^u l)_0$. Its invariant probabilities satisfy
\[
 \pi_0=\frac{1-\delta}{1-\delta+\varepsilon},\quad
 (1-s)\pi_i=\varepsilon\pi_{i-1}\ (0<i<m),\quad
 (1-\delta)\pi_m=\varepsilon\pi_{m-1}.
\]
The common row diameter bounds the difference between the sum and $T\pi l$ by $L\sum_{u\ge0}\delta^u=L/(1-\delta)$. For fixed $\varepsilon$, $Tl_0$ eventually exceeds $j_0$. Hence
\[
 \liminf_{T\to\infty} D^{\rm stat}_{T,n}\ge
 \frac{\pi l}{l_0}=\pi_0\left(1+\frac{m-1}{1-s}+\frac{1}{1-\delta}\right).
\]
Now let $\varepsilon$ decrease to zero. The upper bound with $K=1$ gives the limit.\done

For scale, take $n=3$, $\delta=1/2$, $\varepsilon=1/4096$, $L=1/4$ and $T=2^{32}$. Then $J_T(0)=262144/2049$. The mixing remainder just proved gives $S_T(0)/J_T(0)>4.99$ against a ceiling of five. The size of the horizon illustrates how slowly this family approaches the ceiling.

The order of limits matters. The wait for a distant state grows as $\varepsilon$ falls. The theorem gives a sharp uniform ceiling and a limiting supremum, without asserting attainment at any prescribed finite horizon. At fixed $n$, a ratio growing proportionally to $\ln T$ requires at least order $\ln T$ distinct loss vectors. The repeated two-state construction uses only that many. Changing transition opportunities alone cannot sustain the growth.

\topic{How much can a fixed margin change?} In the two-action model of Section~\ref{sec:embed}, take $l_m=\min\{L,\delta/2\}$. On successor zero let the chosen and alternative costs be $l_i,0$, and elsewhere $0,1$. Both actions use the same row. Under nominal $Q_i$ the margin is at least $\delta/2$ for $i>0$ and at least $\varepsilon/2$ for $i=0$. Reset incurs regret $l_i$. Thus the example has strict preferences, with no common positive lower bound as $\varepsilon$ decreases.

\begin{corollary}[A uniform margin]\label{cor:margin}
In the decision class of Section~\ref{sec:embed} with $T\ge1$, $0<\delta<1$, $n\ge2$, one loss profile and nominal margins at least $\mu>0$, the stationary ceiling improves to
\[
 \frac{S_T}{J_T}\le 1+\frac{n-1}{1-\delta}
   -\min\left\{1,\frac{(1-1/T)\mu}{(2+\mu)(1-\delta)}\right\}
 \quad (J_T>0).
\]
\end{corollary}
\proof Let $u,v$ index the two smallest maxima, in ascending order. Under the split plan write $w_i$ for expected visits and $R_i=w_i L_i/J_T$. The visit argument works for any target state, including $u$, so $R_i\le1/(1-\delta)$ for each $i$. If $L_u=0$ its contribution vanishes, giving $(n-1)/(1-\delta)$. Otherwise the nominal and collecting rows at $u$ differ in expected contrast by at least $\mu$. Since the contrast has span at most two, their TV distance is at least $\tau=\mu/2$. One row must put at least $\tau$ outside $u$, by the overlap at $u$. At each date use such a row at $u$ and collect elsewhere. Under this plan the probabilities $q_d=\Pr(X_d\ne u)$ satisfy $q_{d+1}\ge\tau(1-q_d)$. Summing gives $\sum_{d<T}q_d\ge(T-1)\tau/(1+\tau)=cT$. Thus $J_T\ge cT L_v$. Also $J_T\ge T L_u$, so $R_u\le w_u/T\le1-w_v/T\le 1-cR_v$. Therefore $\sum_iR_i\le1+(n-1-c)/(1-\delta)$ when $L_u>0$. Taking the larger of the two ceilings subtracts the smaller of $1$ and $c/(1-\delta)$ from the original bound.\done

This estimate isolates the cost of maintaining a uniform preference at the least costly state. Its sharpness across the full range of margins remains open.

\section{Interpreting the bounds in inventory decisions}\label{sec:inventory}

Three comparisons are useful here. The first holds shared exposure fixed and varies the horizon in a constructed example. The second asks whether a change in a decision rule reaches any realized order. The third holds the rule fixed and changes only the way its exposure is evaluated. The last two use some of the same historical prices. They answer different questions and do not provide independent replications.

\subsection{A controlled comparison at a fixed exposure floor}
Set \(\delta=1/2\) and take the two-state decision model of Section~\ref{sec:states} with \(C=\mu=1/8\). For each block length \(m\), repeat the block \(2^{m-1}\) times. Each repetition uses \(m\) active dates and one reset. Thus \(J=1/8\) exactly. The last column of Table~2 minimizes (2) over \(1\le h\le T\) with the common, conservative loss cap \(L=1\) and floor \(j_0=1/8\).

\begin{table}[!ht]
\centering
\caption{Exact values for the two-state construction. The last column is a bound for all state counts, rounded upward to three decimals.}\label{tab:blocks}
\medskip
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
Length \(m\) & Blocks & Dates & \(J\) & \(S\) & \(S/J\) & Ratio bound\\
\midrule
1 & 1 & 2 & \(1/8\) & \(1/8\) & 1 & 2.000\\
2 & 2 & 6 & \(1/8\) & \(1/4\) & 2 & 5.000\\
3 & 4 & 16 & \(1/8\) & \(3/8\) & 3 & 7.250\\
4 & 8 & 40 & \(1/8\) & \(1/2\) & 4 & 9.000\\
5 & 16 & 96 & \(1/8\) & \(5/8\) & 5 & 10.360\\
6 & 32 & 224 & \(1/8\) & \(3/4\) & 6 & 11.672\\
7 & 64 & 512 & \(1/8\) & \(7/8\) & 7 & 12.958\\
8 & 128 & 1,152 & \(1/8\) & \(1\) & 8 & 14.113\\
\bottomrule
\end{tabular}
\end{table}

Consider the final row. The shared bound is $1/8$, so a factor of eight adds $7/8$ of a cost unit to the allowance. Now take just one block of eight dates without the reset. Its shared bound is $(1/8)2^{-7}=1/1{,}024$. The ratio is still eight, yet the excess is only $7/1{,}024$. Reporting the factor alone would conceal a 128-fold difference in the amount at stake.

\topic{Which denominator enters the bound?} Two earlier periodic examples used a different floor, $j_0=1/5$, with $\delta=1/2$ and $L=1$. For $J_T\ge j_0$, (2) gives
\[
 \frac{S_T}{J_T}\le U_T(J_T)\le U_T(j_0),\qquad
 U_T(x)=\min_{h\in\{1,\ldots,T\}}\left\{h+\frac{(T-h)L\delta^h}{x}\right\}.
\]
The last bound covers every instance meeting the floor. At $T=12$ and $18{,}000$ it equals $6.09375$ and $17.3720703125$, attained at $h=5$ and $16$, respectively. The earlier estimate $5.938$ suggests an off-by-one error. Counting six later dates instead of seven gives $5+6(5)/32=5.9375$. The equality example at $T=h+1$ in Section~\ref{sec:interleave} rules out dropping a charge in general.

In the two examples $N$ blocks of length $T/N$ give $J_T=NL\delta^m$ at depth $m$. The pairs $(N,m)=(2,2)$ and $(1000,12)$ give $J_T=1/2$ and $125/512$, respectively. Using the latter exposure at $h=16$ gives $16+17984/16000=17.124$ exactly. This tighter bound applies to that example. The supplement gives both constructions and the integer minimizations. These arithmetic matches cannot identify the original calculations.

\subsection{A change of instructions without a change of orders}\label{sec:locked}

On Sunday, 5 January 2025, the inventory rule in a historical procurement exercise prescribed waiting if the store opened empty. Increasing each of the next two expected purchase prices by ten model cost units changed that instruction to buying. The store opened with one unit. At that stock both rules prescribed waiting. The change was real in the policy table and absent from the order ledger.

We fixed the primary comparison before scoring the 2025 data. We used demand and demand forecasts for the Midcontinent Independent System Operator (MISO) from Form EIA-930~\cite{eia} and day-ahead Michigan Hub prices from MISO~\cite{miso}. Daily system peaks and daily mean prices are proxies for a stylized store. We used 182 complete dates in the second half of 2024 for training and 364 in 2025 for evaluation. The incomplete 24 July record was omitted. The next stretch restarted empty. A three-date rolling optimization allowed one purchase per date and capacity for two units. Both policies use the current forecast and price and lagged observations. The files cannot establish which revisions were available when orders were placed.

We converted the daily demand peak and its forecast into three categories using their respective training medians and 80th percentiles. The reference model conditions on the previous demand category. A second model adds price categories and weekend status and uses representative prices for future dates. The primary test asked whether these changes reduced total cost. It did not. The expanded model cost $15{,}934.43$ units, compared with $15{,}912.86$ for the lagged reference. The difference was $+21.57$, or $+0.0593$ per day. The central 95\% range from 5,000 paired resamples of 14 historical blocks was $[-0.7072,0.8110]$ per day. The blocks contained up to 28 consecutive dates and stopped at gaps. Resampling the daily differences preserves the realized inventory histories. It does not simulate the inventory that a new ordering of the days would produce. The prespecified criterion required a negative total difference and a negative upper endpoint. Neither condition held. The range also includes improvements, so the exercise does not establish that the more elaborate model is intrinsically worse.

The Sunday adjustment was a secondary comparison with the lagged rule. It changed 30 entries in the ordering table. The advice for an empty store changed 27 times. On those dates the store opened with one unit 26 times and two units once. The three changes at one unit occurred when the store opened empty. All realized orders agreed. The explanation follows by induction. From a common opening stock, equal orders followed by the same demand give equal closing stocks. Disagreements elsewhere in the table cannot separate the two paths. This is a statement about the observed path. Under other feasible demand sequences the disputed states could be reached.

\subsection{How much does enforcing a shared law remove?}\label{sec:stress}

We now hold the ordering policy fixed. We take the first Sunday and first Monday of each month in 2025 and use the Michigan Hub price on each starting date and the next three dates. For each of these 24 price paths the opening stock is zero, one or two. The resulting 72 starts overlap in calendar time. Demand is synthetic. Both planners know the four prices in advance, which makes this a retrospective calculation.

For stock $s$, order $a\in\{0,1\}$ with $s+a\le2$, demand $z\in\{0,1,2\}$ and price $c$ (ticks divided by 2,400), the closing stock and cost are
\[
       s'=[s+a-z]_+,\qquad ca+100[z-s-a]_++2s'.
\]
Unmet demand is lost and final stock has no salvage value. The reference rule waits in a tie and optimizes under independent demands with probabilities $(6,4,2)/12$. At each date the alternative law is either this vector or one of the six transfers of $1/12$ from one coordinate to another. For each of $7^4=2{,}401$ law sequences, demand draws are independent conditional on the sequence. The comparator knows the laws in advance but cannot see future draws.

For each start, $W$ maximizes the expected cost difference between the reference and optimal rules facing a common demand schedule. A separate maximization gives $\Ssched$. It weights the maximum loss at each stock by the probability that the reference rule reaches that stock under the candidate schedule. The other two quantities are $J$ and $S$. They use the row-specific loss $[e-q\cdot \chi]_+$ and permit choices that vary with inventory. We obtain $e$ by taking the largest positive expected contrast error over all feasible current laws and future sequences at the node, using zero if there is no positive error. This requires solving the finite scenario problems. Its purpose is to audit the bound.

\begin{table}[!ht]
\centering\small
\caption{Four-day inventory results by opening stock. Each row averages the same 24 price paths. The last column counts starts with a strictly smaller shared bound.}\label{tab:inventory}
\medskip
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Stock & Regret $W$ & Schedule \normalsize$\Ssched$ & Shared $J$ & Split $S$ & $S-J$ & $J<S$\\
\midrule
0 &5.1608&7.2339&7.2097&7.4290&0.2193&18/24\\
1 &4.8502&7.4247&7.2326&7.5457&0.3130&19/24\\
2 &4.1841&5.9994&5.9769&6.1393&0.1624&18/24\\
\midrule
All &4.7317&6.8860&6.8064&7.0380&0.2316&55/72\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:inventory} reports the exact enumerations rounded to four decimals. The mean allowance falls by 0.2316 model units. As a fraction of the original allowance the reduction is $\sum(S-J)/\sum S=3.29\%$. This is a weighted average of percentage reductions, with weights proportional to the split bounds. It answers how much of the combined allowance disappears if all 72 calculations are revised.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=5.24cm,y=.308cm,font=\small]
\foreach \y in {0,3,6,9,12,15}{
  \draw[ink!17,thin] (0,\y)--(2.04,\y);
  \node[left] at (0,\y){\y};
}
\foreach \x in {0,0.5,1.0,1.5,2.0}{
  \draw[ink] (\x,0)--(\x,-.26) node[below] {\x};
}
\draw[ink] (0,15)--(0,0)--(2.04,0);
\node[rotate=90] at (-.195,7.5){Reduction in the split bound (\%)};
\node at (1.02,-2.45){Reduction in model cost units, $S-J$};
\foreach \x/\y in {0.0000000/0.0000000,0.0156404/0.3313839,0.0195505/0.3693077,0.0418499/0.7123814,0.0541377/6.0046086,0.0585899/0.7370596,0.0623360/0.6289990,0.0757928/6.5557113,0.0781732/1.2205434,0.0872704/0.7005643,0.0913484/1.1492286,0.0925106/1.5432431,0.0944252/2.0556387,0.1094425/1.4378662,0.1278877/1.3781874,0.1295149/1.8258673,0.1321952/2.1811830,0.1616898/2.2701949,0.2047020/4.9832670,0.2149942/1.6832597,0.2197193/3.2015490,0.2237413/2.1306787,0.2263657/2.7232323,0.2435909/3.0482101,0.2545312/5.7603149,0.2655237/3.9280911,0.2865828/5.7913414,0.3031250/3.8673209,0.3076071/3.5802043,0.3132378/2.4840766,0.3195370/11.9434365,0.3410272/3.4270327,0.3717332/4.6906348,0.4077324/3.1466935,0.4193924/13.7380573,0.4239005/5.4591703,0.4243750/4.5557532,0.5687886/3.2564591,0.5934606/6.2569492,0.6415953/6.2258892,0.9047608/10.1294352,0.9115567/9.0699862,1.0021947/8.2353505,1.2388035/8.6638874,1.9614222/10.9728917} {\filldraw[draw=white,line width=.3pt,fill=sea] (\x,\y) circle (2.25pt);}
\draw[thin] (.419392,13.738)--(.55,14.5) node[right]{7 Dec., empty};
\draw[thin] (1.961422,10.97289)--(1.82,12.5) node[left]{6 Oct., one unit};
\draw[thin] (0,0)--(.41,.87) node[right]{17 ties};
\end{tikzpicture}
\caption{Absolute and proportional reductions rank the starts differently. The vertical axis is $100(S-J)/S$. The 72 starts give 45 distinct points, with exact coincidences plotted once. All split bounds are positive.}\label{fig:starts}
\end{figure}

The largest proportional reduction occurred on 7 December with an empty store. The split bound was 3.0528, the shared bound 2.6334 and the worst expected regret 2.5164. Enforcing a single law removed 13.74\% of the split bound. Ranking by the number of cost units removed gives a different priority. On 6 October with one unit, the bound fell from 17.8752 to 15.9137. The proportional reduction was smaller at 10.97\%, yet the amount removed was more than four times as large (Figure~\ref{fig:starts}).

The experiment also illustrates why a small demand radius cannot be substituted for the diameter in Theorem~2. Two feasible demand laws are at most $1/6$ apart in total variation. Yet opening a date with different stocks changes the map from demand to closing stock. With no stock after ordering, the next state is certainly empty. With two units after ordering, the next state is empty only if demand is two, which can have probability as low as $1/12$. These two rows are $11/12$ apart. Across the 96 window--date combinations, the largest distance between feasible successor rows was $7/12$ in 91 and $11/12$ in five. A bound based on the smaller demand diameter would miss the effect of the inventory carried into the decision.

\subsection{How much can be attributed to inventory dependence?}\label{sec:decomp}

One part of the calculation still needs a control. An analyst who specifies one distribution for Tuesday must use it whether the store opens full or empty. The shared recursion may choose the Tuesday distribution after seeing the stock. To measure the price of that freedom, keep exactly the losses used in $J$ and commit to one law per date. Call the resulting value $\Js$.

Write $\sigma=(q_0,\ldots,q_{T-1})$ for a schedule and $w_d^\sigma$ for the stock probabilities under the fixed ordering rule. Let $r_{d,i}^\sigma$ denote its true local disadvantage against the optimum for that schedule. In the following display, $\langle w,v\rangle$ is an average over stock. All schedules in the product of the daily menus are allowed. Then
\begin{align*}
 W&=\max_\sigma\sum_d\langle w_d^\sigma,r_d^\sigma\rangle,\\
 \Js&=\max_\sigma\sum_d\langle w_d^\sigma,\ell_d(q_d)\rangle,\qquad
 \Ssched=\max_\sigma\sum_d\langle w_d^\sigma,L_d\rangle.
\end{align*}
The subscript indicates that the law governing demand is fixed across stocks on a given date. The first equality follows by telescoping. Each $q_d$ applies to both action evaluations. Different orders can induce different successor rows under that same demand law. The cap $L_d$ maximizes immediate loss separately at each stock. In the seven-law menu it also equals the span bound evaluated at the full radius. When the contrast varies, moving $1/12$ from a largest entry to a smallest one is feasible and attains the span term. For a single feasible action we duplicate it, giving zero loss.

\begin{proposition}[Two orders of relaxation]\label{prop:decomp}
For finite schedules, if $0\le r_{d,i}^\sigma\le\ell_{d,i}(q_d)$ for every schedule, then
\[
 W\le \Js\le J\le S,\qquad W\le \Js\le \Ssched\le S .
\]
Moreover $\Js=J$ precisely when some schedule selects a shared Bellman maximizer at every stock visited with positive probability on each date.
\end{proposition}
\proof For a fixed schedule the three sums are ordered term by term. Allowing the transition choice to depend on stock gives $J$ from $\Js$ and $S$ from $\Ssched$. For the equality test write $u_d=J_{T-d}$, and start at $i_0$. The difference
\[
 u_0(i_0)-\sum_d\langle w_d^\sigma,\ell_d(q_d)\rangle
 =\sum_{d,i}w_d^\sigma(i)
  \left[u_d(i)-\ell_{d,i}(q_d)-p_{d,i}(q_d)u_{d+1}\right]
\]
telescopes since $w_{d+1}^\sigma$ is the forward image of $w_d^\sigma$. Every bracket is nonnegative. The minimum over the finite set of schedules is zero exactly under the stated condition.\done

The qualification about positive probability matters in the data. In 15 of the 72 starts, a single schedule attains $J$. Requiring its law to maximize at every stock, including unreachable stocks, would reject all 15. We checked the criterion for every one of the $72\times2{,}401$ start--schedule pairs, retaining all ties.

For an example of strict inequality, start on 6 October with two units. The first maximizing schedule for $\Js$ puts probabilities $1/6,5/12,5/12$ on the three stocks the next morning. The maximizing law indices in $J$ are then $\{1,2\},\{6\},\{3\}$ in the enumeration of the supplement. This schedule cannot achieve $J$. Maximizing over all schedules gives $\Js=9.4533$ against $J=11.1672$, the largest gap in the sample.

\begin{table}[!ht]
\centering\small
\caption{Where the excess enters. Means are in model cost units. Each share divides the sum of the increments by the combined $S-W$ over all 72 starts.}\label{tab:steps}
\medskip
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lr r r@{}}
\toprule
Evaluation & Mean & Increment & Share\\
\midrule
Exact regret $W$ & 4.7317 & --- & ---\\
Bound local loss on a schedule \normalsize$\Js$ & 6.5980 & 1.8663 & 80.92\%\\
Choose a law at each stock $J$ & 6.8064 & 0.2084 & 9.04\%\\
Separate immediate loss from transition $S$ & 7.0380 & 0.2316 & 10.04\%\\
\bottomrule
\end{tabular*}
\end{table}

The local allowance accounts for four fifths of the excess (Table~\ref{tab:steps}). The other two shares depend on which restriction we relax first. Reversing the last two steps attributes 12.49\% to $\Ssched-\Js$ and 6.59\% to $S-\Ssched$. Neither allocation measures a unique causal contribution. Indeed $J$ was below $\Ssched$ in 38 starts, above it in 26 and equal in eight.

Does stock dependence explain most of the excess \emph{left after sharing}? The denominator now excludes the cost of splitting. Using the unrounded sums for all 72 starts gives
\[
 \frac{\sum(J-\Js)}{\sum(J-W)}
 =\frac{746{,}793{,}240}{7{,}434{,}045{,}240}
 \simeq 10.04558\% .
\]
The share is $10.05\%$, well below half. Using only the displayed means gives $10.04\%$. The share was $71.09\%$ in September alone, which contributed just $1.31\%$ of the denominator, and ranged from $4.98\%$ to $19.22\%$ over all $4{,}096$ choices of one window per month (supplement).

\subsection{When does sharing change a certification verdict?}\label{sec:budget}

Suppose a planner will accept a fixed rule if its bound on regret is no greater than $b$ cost units. A failure to pass leaves the rule uncertified. The regret itself could still be small. Start $i$ newly passes when $J_i\le b<S_i$. Each such interval contributes its length to the total reduction, giving
\[
  N(b)=\#\{i:J_i\le b<S_i\},\qquad
  \int_0^\infty N(b)\,db=\sum_i(S_i-J_i).
\]
A large area can arise from many intervals that hardly overlap. Sharing improved 55 individual bounds, yet no single budget changed more than five verdicts (Figure~\ref{fig:budgets}). At $b=3$, the empty store on 7 December was the only change. Seven starts passed using $S$, eight using $J$, and 15 had $W\le3$. The example motivated this budget after we had seen the original prices and results. It has no operational calibration.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=.805cm,y=.69cm,font=\small]
\foreach \y in {0,1,2,3,4,5}{
 \draw[ink!15] (0,\y)--(18,\y);
 \node[left] at (0,\y){\y};
}
\draw[ink!80] (0,5.2)--(0,0)--(18,0);
\foreach \x in {0,2,4,6,8,10,12,14,16,18}{
 \draw[ink] (\x,0)--(\x,-.11) node[below]{\x};
}
\node[rotate=90] at (-.97,2.6){Newly certified starts};
\node at (9,-1.18){Common regret budget $b$ in model cost units};
\draw[densely dashed,ink!45] (3,0)--(3,4.8);
\draw[sea,line width=1.12pt,line join=round] plot coordinates {(0.0000000,0) (0.8474653,0) (0.8474653,1) (0.9016030,1) (0.9016030,0) (1.0803414,0) (1.0803414,1) (1.1561343,1) (1.1561343,0) (2.3558825,0) (2.3558825,2) (2.6333854,2) (2.6333854,3) (2.6754196,3) (2.6754196,1) (3.0527778,1) (3.0527778,0) (3.9030845,0) (3.9030845,2) (4.1077865,2) (4.1077865,0) (4.1641725,0) (4.1641725,1) (4.4187037,1) (4.4187037,0) (4.4990451,0) (4.4990451,2) (4.5934703,2) (4.5934703,0) (4.6618866,0) (4.6618866,1) (4.7040914,1) (4.7040914,3) (4.7197319,3) (4.7197319,1) (4.9484693,1) (4.9484693,0) (5.2742843,0) (5.2742843,1) (5.2938349,1) (5.2938349,0) (5.8328009,0) (5.8328009,2) (5.8746508,2) (5.8746508,0) (5.9020476,0) (5.9020476,2) (5.9285166,2) (5.9285166,3) (5.9945583,3) (5.9945583,1) (6.0607118,1) (6.0607118,0) (6.3266155,0) (6.3266155,2) (6.4047888,2) (6.4047888,0) (6.4940885,0) (6.4940885,2) (6.6431877,2) (6.6431877,4) (6.7596123,4) (6.7596123,2) (6.8629070,2) (6.8629070,0) (6.9605980,0) (6.9605980,1) (6.9638185,1) (6.9638185,2) (7.0933333,2) (7.0933333,1) (7.1222878,1) (7.1222878,0) (7.3410243,0) (7.3410243,1) (7.5020110,1) (7.5020110,2) (7.5349884,2) (7.5349884,3) (7.5532755,3) (7.5532755,4) (7.6114535,4) (7.6114535,3) (7.7476842,3) (7.7476842,4) (7.7649248,4) (7.7649248,3) (7.8381134,3) (7.8381134,2) (7.8573206,2) (7.8573206,4) (7.8905488,4) (7.8905488,5) (7.9250087,5) (7.9250087,4) (7.9486690,4) (7.9486690,2) (7.9491387,2) (7.9491387,1) (7.9912751,1) (7.9912751,0) (8.0272357,0) (8.0272357,1) (8.0860262,1) (8.0860262,2) (8.2842785,2) (8.2842785,3) (8.3123920,3) (8.3123920,2) (8.5918856,2) (8.5918856,1) (8.8907697,1) (8.8907697,2) (8.8913638,2) (8.8913638,3) (8.9319965,3) (8.9319965,2) (9.1386979,2) (9.1386979,3) (9.1515278,3) (9.1515278,4) (9.2794155,4) (9.2794155,3) (9.3151447,3) (9.3151447,2) (9.4848245,2) (9.4848245,1) (9.6100656,1) (9.6100656,2) (9.6636844,2) (9.6636844,3) (9.8480189,3) (9.8480189,4) (9.9103549,4) (9.9103549,3) (9.9510928,3) (9.9510928,2) (10.0502546,2) (10.0502546,1) (10.2772000,1) (10.2772000,3) (10.3052797,3) (10.3052797,2) (10.5009414,2) (10.5009414,0) (11.1672295,0) (11.1672295,1) (12.1694242,1) (12.1694242,0) (12.2965924,0) (12.2965924,1) (12.3698939,1) (12.3698939,2) (12.4571644,2) (12.4571644,1) (12.5497560,1) (12.5497560,2) (12.5574981,2) (12.5574981,3) (12.6098302,3) (12.6098302,2) (12.7724923,2) (12.7724923,1) (12.9574884,1) (12.9574884,0) (13.0596687,0) (13.0596687,1) (14.2984722,1) (14.2984722,0) (15.9137399,0) (15.9137399,1) (16.8976852,1) (16.8976852,2) (17.4664738,2) (17.4664738,1) (17.8751620,1) (17.8751620,0) (18.0000000,0)};
\fill[ink] (3,1) circle (2pt);
\draw[ink,thin] (3,1)--(2.30,3.76);
\node[anchor=south] at (2.1,3.78){$b=3$};
\draw[ink,thin] (7.91,5)--(9.24,5.42) node[right]{Five starts at $b=7.90$};
\end{tikzpicture}
\caption{Number of additional starts certified at a common budget. The peak of five occurs from approximately 7.8905 to 7.9250. The left endpoint is included. The count changes only at a shared or split bound.}\label{fig:budgets}
\end{figure}

\subsection{A tighter allowance and the zero-regret cases}\label{sec:condition}

Five starts have $W=0<J$. The reference rule is optimal for every schedule from each of those starts. Why does the calculation still charge for a mistake? The uniform allowance $e$ uses the largest continuation error it can find. The current law under which that error occurs may differ from the law under which the predicted margin is smallest. Even the shared recursion can then charge for a reversal that no feasible continuation produces.

For a fixed current law $q$ let $\nu$ range over feasible future schedules. Keep the current law fixed when bounding the continuation error. With the date and stock suppressed, define
\[
 \ell^c(q)=\max_\nu[-q\cdot g_\nu]_+
       = [e(q)-q\cdot \chi]_+,\qquad
 e(q)=\max_\nu q\cdot(\chi-g_\nu).
\]
The nominal future is feasible here, so $e(q)\ge0$. Each suffix uses its own optimal continuation. This is the smallest loss depending only on the current state, date and law that bounds every such disadvantage. Write $\Js^c,J^c,S^c$ for the evaluations using $\ell^c$. Each is no larger than its counterpart with the uniform allowance.

\begin{proposition}[Exact detection of zero regret]\label{prop:zero}
Suppose the fixed policy operates on a finite state space with finite daily law menus common to all states. A schedule can combine any feasible prefix with any feasible suffix. The current transition depends only on the date, state and current law, and the local disadvantage depends only on the state and remaining schedule. Then
\[
 W\le \Js^c\le J^c\le S^c,\qquad
 W=0\ \Longleftrightarrow\ S^c=0.
\]
\end{proposition}
\proof Proposition~\ref{prop:decomp} gives the inequalities. If $S^c>0$, a split plan reaches a state with positive conditional loss with positive probability. Choose one path of positive probability to that state. On each earlier date prescribe the transition law used along this path, now at every stock. The same path retains positive probability. At the target date append a current law and future schedule witnessing the positive loss. This is an admissible schedule. All local disadvantages are nonnegative, and one is positive with positive probability, so its expected regret is positive.\done

The ability to combine schedules is essential. Suppose only the schedules $(q,q)$ and $(q',q')$ are feasible. Law $q$ leads high and $q'$ leads low. The only loss is a unit on the second date under $q'$ at the high state. Both schedules have zero regret. The product of the daily menus admits $(q,q')$ and charges one.

Conditioning was an exploratory response to the decomposition. It reduced the mean shared bound from 6.8064 to 6.1296 and certified 11 starts at three. All five zero-regret starts now receive zero even under splitting. There is still an appreciable gap. In 43 starts $\Js^c>W$, since different local maxima can require incompatible future schedules. Computing the exact conditional envelope here already requires solving suffix problems. The comparison measures how much information the uniform allowance discards. It establishes no computational saving.

\subsection{Do the conclusions survive a change of prices?}\label{sec:transfer}

We kept the ordering problem fixed and substituted four previously studied price series (Table~\ref{tab:transfer}), including two from Open Power System Data~\cite{opsd}. The 2025 series excludes all 66 dates in the original windows. Before scoring the panels we predicted that the local allowance would explain more than half the excess and sharing would change at least one verdict at budget three in each panel. All four met the first prediction. Only Austria met the second. In the remaining 2025 sample, the mean bound fell from 6.5301 to 6.3290 and the same 25 starts passed. The supplement describes the partitions, overlapping sensitivity checks and schedules witnessing violations.

\begin{table}[!ht]
\centering\small
\caption{Four retrospective price checks. Each window supplies three starts. Local is the percentage of total excess due to {\normalsize$\Js-W$}. The last four columns count starts at or below three units. Conditioning is exploratory.}\label{tab:transfer}
\medskip
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrr@{}}
\toprule
Price series & Starts & $J<S$ & Local & $S$ & $J$ & \normalsize$J^c$ & $W$\\
\midrule
MISO 2025 remainder &204&154&78.22&25&25&30&36\\
MISO 2024 second half &135&103&74.02&24&24&26&42\\
Austria &198&146&80.24&13&15&26&43\\
Germany--Luxembourg &339&246&80.16&33&33&49&76\\
\bottomrule
\end{tabular*}
\end{table}

\clearpage
\section{Discussion and conclusion}\label{sec:discussion}

Before maximizing two terms separately, identify the laws that realize each maximum. A common maximizer eliminates the local excess. When the maximizers conflict, the support functions in Section~\ref{sec:local} can recover the shared value at the same number of evaluations. The next question is whether that conflict occurs where the policy takes the system. Proposition~\ref{prop:excess} weights its cost by the states visited.

Report the shared exposure in cost units alongside any large ratio. The linear example has a vanishing denominator. Once exposure has a positive floor, the worst growth depends on how the model records past events. At fixed state count, changing the transitions alone cannot sustain logarithmic growth if each state offers the same maximum loss every day. The finite-horizon stationary optimum and the sharp constant under a uniform margin remain open.

The historical exercise changed 30 instructions but no realized orders. In the four-day model a common law lowered most bounds, yet at the chosen tolerance three of four additional price panels produced no new certifications. Conditioning on the current law made a larger difference here. A prospective test would need an operational tolerance, an implementable loss allowance and the forecasts available on each order date. These comparisons imply no financial return.

\subsection*{Evidence, reproducibility and contributions}

The supplement provides inputs, executable checks and a claim map. Exact forward and backward calculations agreed across 172,872 historical-price cases and 28,812 constructed cases. For each of the 84 starts we also summed both policies' costs over all 81 demand paths under a maximizing schedule. A second calculation by Google Co-Scientist matched all five values and the first maximizing schedules and tie counts for $W,\Js,\Ssched$. The four additional panels cover 292 disjoint windows within series, 876 starts and 2,103,276 schedule evaluations before shifting the start dates. These checks use common inputs and assumptions.

Lean proofs cover finite rational counterparts of Theorems~1, 2 and~4 and the construction in Theorem~3. A separate development covers the finite orderings, additive decompositions and occupancy identities of Section~\ref{sec:decomp}. The equality test, zero-regret proof, Theorem~\ref{thm:stat}, Corollary~\ref{cor:margin}, Proposition~\ref{prop:excess}, Appendix~\ref{app:fixed}, decision interpretations and asymptotics are paper arguments. Formal checks do not validate historical inputs or numerical code.

Google Co-Scientist proposed interleaving, the cascade and the duplicated reset state. Appendix~\ref{app:fixed} adapts a subsequent weighted summation argument. OpenAI tools assisted with the stationary limit, margin refinement, conditional allowance, zero-regret proof, drafting, code and verification. The finite decomposition was formalized separately from the uncompiled Co-Scientist draft. These internal cross-checks do not establish independent replication.

\clearpage
\phantomsection\pdfbookmark[1]{References}{refs}
\begingroup
\linespread{.99}\small\selectfont

\endgroup
\clearpage
\appendix
\section{Why a fixed state budget costs a logarithmic correction}\label{app:fixed}

The interleaving argument counts how many dates can be assigned to a single feasible plan. To improve it for a fixed number of states, we count how many different trade-offs between current loss and continuation can be supported at once. The proof constructs an excess for every integer charge from zero to $R$. A state contributes a truncated affine function of that charge before rescaling. Bounding the sum of those contributions is the step that introduces the number of states.

\noindent\textbf{Proposition A.1.} Under Theorem 2, suppose there are at most \(n\) states. For every pair of integers \(T,R\ge1\),
\begin{equation}\label{eq:fixed}
 S_T(i)-R J_T(i)\le
 \frac{(T-1)(n-1)L\delta^R}{R(1-\delta)}
 \left(\frac{1}{1-\delta}+\frac{1}{(1-\delta)^2}\right).
 \tag{A.1}
\end{equation}
Only the \(1/R\) improvement over a constant times \(T\delta^R\) will matter. We make no optimality claim for the constant in parentheses.

\topic{Proof.} Put \(a_t=\min_i J_t(i)\) and, for \(0\le \nu\le R\), set
\[
 E_t(\nu)=\max_i\{S_t(i)-\nu J_t(i)-(R-\nu)a_t\}.
\]
These quantities decrease weakly in \(\nu\). We first establish
\begin{align}
 E_{t+1}(0)&\le L+\delta E_t(0)+(1-\delta)E_t(R),\tag{A.2}\\
 E_{t+1}(\nu)&\le \delta E_t(\nu-1)+(1-\delta)E_t(R)
        \quad(1\le \nu\le R).\tag{A.3}
\end{align}

Fix \(i\) and let \(j\) minimize \(J_{t+1}\). Write \(p=P_i\), \(q=G_i\) and \(r=P_j\) at this date. For \(\nu\ge1\), use the first inequality in (1) once at \(i\), the second \(\nu-1\) times there and the second \(R-\nu\) times at \(j\). The immediate loss cancels. With \(u=R-\nu+1\) and \(v=(q+(R-\nu)r)/u\), the resulting upper bound is
\[
 p(S_t-(\nu-1)J_t)-u\,vJ_t .
\]
By convexity \(\TV(p,v)\le\delta\). Take a common submeasure of mass \(1-\delta\) by scaling the coordinatewise minimum. On this common part the integrand is \(S_t-RJ_t\), bounded by \(E_t(R)\). On the two residual parts of mass \(\delta\), use \(J_t\ge a_t\) in the negative term involving \(v\). The contribution is at most \(\delta E_t(\nu-1)\). Maximizing in \(i\) proves (A.3). For \(\nu=0\) the starting upper bound is \(L+pS_t-RrJ_t\). Apply the same decomposition to \(p,r\) to obtain (A.2).

\topic{Running maximum.} Define
\[
 \Omega_t=\max_{0\le u\le t}E_u(R),\qquad
 \Delta_t=\Omega_{t+1}-\Omega_t,\qquad
 g_t(\nu)=\delta^{-\nu}[E_t(\nu)-\Omega_t]_+.
\]
Here \(\Omega_0=0\) and \(g_t(R)=0\). By (A.2), \(g_{t+1}(0)\le L+\delta g_t(0)\). By (A.3), \(g_{t+1}(\nu)\le g_t(\nu-1)\) for \(1\le \nu\le R\). Hence \(g_t(\nu)\le B=L/(1-\delta)\) everywhere. Applying (A.3) at \(\nu=R\) also gives \(\Delta_t\le\delta^R g_t(R-1)\).

\subsection*{Summing the excess over states and time}
\topic{State count.} At a fixed date the profile \(g_t(\nu)\) is the maximum of at most \(n\) nonnegative sequences of the form
\[
 u_i(\nu)=\delta^{-\nu}[A_i-\nu B_i]_+,\qquad
 A_i=S_t(i)-R a_t-\Omega_t,\quad B_i=J_t(i)-a_t\ge0.
\]
For a state minimizing \(J_t\), we have \(B_i=0\) and \(A_i\le0\). Its sequence vanishes. For any remaining nonzero sequence let \(m\) be its last positive index in \(0,\ldots,R-1\). If \(m\ge1\), then
\[
 \delta^{-m+1} B_i = u_i(m-1)-\delta u_i(m)\le B .
\]
Consequently, for \(1\le j\le m\),
\[
 u_i(m-j)=\delta^j u_i(m)+j\delta^{j-1}\delta^{-m+1}B_i
       \le B(\delta^j+j\delta^{j-1}).
\]
Summing the geometric series and its derivative bounds the sum of each sequence by \(BK_\delta\), where \(K_\delta=(1-\delta)^{-1}+(1-\delta)^{-2}\). This also covers \(m=0\). Bounding the maximum by the sum, we obtain \(\sum_{\nu=0}^{R-1}g_t(\nu)\le(n-1)BK_\delta\).

\topic{Time.} Put \(M_t=\sum_{\nu=0}^{R-1}\nu g_t(\nu)\). The shift inequality gives
\[
 M_{t+1}\le\sum_{j=0}^{R-2}(j+1)g_t(j)
 =M_t+\sum_{j=0}^{R-1}g_t(j)-R g_t(R-1).
\]
For \(R=1\) the first sum is empty. Since \(g_t(R-1)\ge\Delta_t/\delta^R\), summing over \(0\le t<T\) yields
\[
 R \Omega_T/\delta^R\le\sum_{t=0}^{T-1}\sum_{j=0}^{R-1}g_t(j)-M_T
 \le (T-1)(n-1)BK_\delta .
\]
We used \(M_0=0\), \(M_T\ge0\) and \(g_0=0\). As \(S_T(i)-RJ_T(i)\le \Omega_T\), this proves (A.1).\done

\topic{Proof of Corollary 3.1.} Let \(Y=TL/j_0\), \(u=\ln Y\) and \(\lambda=\ln(1/\delta)\). For large \(T\), choose \(R=\lceil(u-\ln u)/\lambda\rceil\). Then \(Y\delta^R\le u\) and \(R\ge u/(2\lambda)\). Dividing (A.1) by \(J_T(i)\ge j_0\) gives an upper bound of \(R+O(1)\) for fixed \(n,L,\delta,j_0\). Since \(u=\ln T+O(1)\), the lower construction in Section~\ref{sec:states} matches both logarithmic terms. \done

\par\medskip\noindent\textbf{Corollary A.2 (state count).} Fix $\delta,L,j_0$ as in Theorem~3. Suppose a family with $J_T(i)\ge j_0$ has ratio at least $x-\Gamma$ for $x=\log_{1/\delta}T$ and fixed $\Gamma\ge0$. Set $R=\lfloor x-\Gamma-1\rfloor$ for all sufficiently large $T$. Then $S_T(i)-R J_T(i)\ge j_0$ and $T\delta^R\le\delta^{-\Gamma-2}$. By (A.1),
\[
 n-1\ge \frac{j_0(1-\delta)\delta^{\Gamma+2}}{L K_\delta}\,R .
\]
Thus the state count must grow at least logarithmically. The cascade in Theorem~3 attains this order. This comparison does not determine the smallest leading constant in the state count.\done
\end{document}